\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,margin=1.02in,top=1.02in,bottom=.99in,headheight=15pt]{geometry}
\usepackage{booktabs,xcolor,hyperref,fancyhdr}
\definecolor{ink}{RGB}{23,50,75}
\definecolor{accent}{RGB}{0,104,107}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,
pdftitle={A Hadamard matrix of order 7924}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\J}{\mathbf J}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}

\begin{document}
\thispagestyle{plain}
\noindent{\small\color{accent}\bfseries COMBINATORICS\quad / \quad CONSTRUCTION AND CERTIFICATE
\hfill 28 DECEMBER 2026}\par
\vspace{7pt}\hrule\vspace{14pt}
\noindent{\LARGE\bfseries\color{ink}A Hadamard matrix of order 7924}\par
\vspace{9pt}
\noindent
We construct a real Hadamard matrix of order $7924=4\cdot 7\cdot 283$.
This order was listed as open in Table~5 of Egan, Kotsireas, London and \'O Cath\'ain
\cite{survey} and in the December 2026 Hadamard Matrix Explorer
\cite{explorer}. We match the zero positions in two weighing matrices
by using an order-seven action on a Paley conference matrix and a
Goethals--Seidel array over $\Z/71$. Four words of eleven symbols give
the complete search certificate. All verifications below are finite.

\sect{Pairing at width two}

A weighing matrix $W(v,k)$ is a $v\times v$ matrix over $\{0,\pm1\}$ with
row Gram matrix $kI$. A Hadamard matrix of order $v$ is a $W(v,v)$.
The following matching criterion uses the two matrices and complementary
row pairing of Young \cite[\S\S2,4]{young}. Exact agreement of the
omissions makes one copy of each matrix sufficient.

\begin{lemma}\label{matching}
Let $u>0$, $k=u+1$, $a=m-u>0$ and $w=m+u$.
Suppose $P$ is a $W(w,m-1)$ whose zero indicator is $Z_A\oplus Z_E$
with blocks of order $a,2u$, respectively. Assume $Z_E$ has ones on the
diagonal. Put $S=\J_{2u}-Z_E+I_{2u}$, where $\J$ denotes an all-ones
matrix. Suppose the rows of $S$ can be matched bijectively to their
complements among the rows of $S\tr$. Suppose also that $C$ is a
symmetric conference matrix of order $a$ and that $V,V'$ are
$W(a,k)$ satisfying
\begin{equation}\label{conditions}
      |V'|=Z_A,\qquad |V|=Z_A\tr,\qquad C(V')\tr=VC.
\end{equation}
Then there is a Hadamard matrix of order $4m$.
\end{lemma}
\begin{proof}
Take the direct sum of the matrices
\[
 W_1=\begin{pmatrix}P&I_w\\ I_w&-P\tr\end{pmatrix},
 \qquad W_2=\begin{pmatrix}C&V\\ V'&-C\end{pmatrix}.
\]
Both have weight $m$, by multiplication and \eqref{conditions}. Label
the column halves of $W_1$ by $A\cup E,A'\cup E$ and those of $W_2$
by $A,A'$, with $A,A',E$ disjoint of sizes $a,a,2u$. Thus each of the
$2m$ labels appears on two columns.

For $i\in A$ the top row at $i$ in $W_1$ sees all of $E$, the labels in
$A$ outside row $i$ of $Z_A$, and label $i'$ in $A'$. The bottom row
at $i$ in $W_2$ sees exactly the complementary labels. Pair them.
Use $Z_A\tr$ to pair the bottom rows at $i$ in $W_1$ with the top
rows at $i$ in $W_2$. On $E$ the remaining top and bottom rows of $W_1$
see $A$ and $A'$ respectively, together with the rows of $S$ and $S\tr$.
The hypothesis pairs these too, without a repeated label.

Apply $\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$ to each
row pair. Each new row now has one sign per label. Apply the same
matrix to each pair of like-labelled columns. All entries are signs
and the Gram matrix has been multiplied by four.
\end{proof}

\newpage
\sect{An order-seven action on the Paley matrix}
Write
\begin{equation}\label{parameters}
 p=28h-15,\qquad m=p+8,\qquad w=28h,\qquad a=p+1=14(2h-1).
\end{equation}
Here $p$ is an odd prime power, hence $p\equiv1\bmod4$. We use
$u=7$, $k=8$. Let $D$ be the circulant of order seven with
\[
 D_{xy}=\mathbf1_{\{1,2,4\}}(y-x),\qquad
 Z=(\J_7-D)\otimes\J_2\qquad(x,y\in\Z/7).
\]
Thus $D+D\tr=\J_7-I_7$ and $DD\tr=2I_7+\J_7$.
If $Z_E=Z$, then $S=D\otimes\J_2+I_{14}$. Match $(x,t)$ to
$(x,1-t)$ for $t\in\{0,1\}$. The two rows of $S$ and $S\tr$ are
complementary since they see opposite tags at $x$ and opposite
orientations of the tournament elsewhere.

\begin{lemma}\label{paley}
The matrices in \eqref{conditions} exist with $Z_A$ the direct sum
of $2h-1$ copies of $Z$.
\end{lemma}
\begin{proof}
Identify $\F_{p^2}$ with an ordered two-dimensional vector space over
$\F_p$. Let $g$ be a primitive element and take representatives $v_j=g^j$,
$0\le j<a$, of the projective points. With $\chi$ the quadratic character
of $\F_p$, extended by zero, set
\[
 C_{ij}=\chi(\det(v_i,v_j)),\qquad
 T e_j=e_{j+1}\ (j<a-1),\quad T e_{a-1}=-e_0 .
\]
This is Paley's symmetric conference matrix \cite{paley}. Indeed,
$\chi(-1)=1$. The two determinant forms at different points are
independent, so the sum of the product of their characters over the
whole vector space is zero. This sum is $p-1$ times the row inner
product. Each row has just one zero, on the diagonal.

Multiplication by $g$ has determinant $g^{p+1}$, a nonsquare in $\F_p$,
which also accounts for the minus sign on wrapping. Thus
$T\tr CT=-C$ and $T^a=-I$. Put
\[
 J=T^{a/2},\qquad X=T^{-2a/7},\qquad F=-I+X+X^2+X^4 .
\]
Here $J$ is skew and anticommutes with $C$ since $a/2$ is odd.
The matrix $X$ commutes with $C,J$ and has order seven. The six ordered
differences of distinct elements of $\{1,2,4\}$ exhaust the nonzero
residues modulo seven. Since $\{1,2,4\}$ and its negative partition
these residues, $FF\tr=4I$. Take
\[
                         V=(I+J)F,\qquad V'=(I+J)F\tr .
\]
Both Gram matrices are $8I$ and $C(V')\tr=CF(I-J)=VC$.

Finally order the indices by triples $(r,x,t)$ using the bijection
\[
   (r,x,t)\longmapsto r+(2a/7)x+(a/2)t\pmod a,\quad
     0\le r<a/14,\quad x\in\Z/7,\quad t=0,1 .
\]
Indeed $2a/7$ and $a/2$ generate subgroups of orders seven and two.
Ignoring signs, $X$ decreases $x$ by one and $J$ switches $t$.
The eight terms in each row of $V'$ are disjoint, with both tags
at differences $0,-1,-2,-4$ in column minus row. This gives exactly
$Z$ in each orbit. The support of $V$ is its transpose.
\end{proof}

\newpage
\sect{Two autocorrelation conditions for the large block}

For four words $s_0,s_1,s_2,s_3$ of length $h$ over the six letters
$\pm\mathsf X,\pm\mathsf Y,\pm\mathsf Z$, use either of the substitutions
\[
\begin{array}{c|rrr}
             &\mathsf X&\mathsf Y&\mathsf Z\\ \hline
 \alpha &1&2&0\\
 \beta &3&-1&7
\end{array}
\]
extended by sign. Write
$R_f(t)=\sum_{j=0}^3\sum_{i\bmod h} f(s_j(i))f(s_j(i+t))$.

\begin{theorem}\label{criterion}
Under \eqref{parameters}, suppose there are four such words with
exactly two occurrences of $\pm\mathsf X$ in total and
\begin{equation}\label{acf}
 R_\alpha(t)=(14h-4)\mathbf1_{t=0},\qquad
 R_\beta(t)=(28h-8)\mathbf1_{t=0}\qquad(t\in\Z/h).
\end{equation}
Then there is a real Hadamard matrix of order $4(28h-7)$.
\end{theorem}
\begin{proof}
Use the four words as the first rows of circulants $A,B,C_0,D_0$,
with entry $(i,j)$ read at $j-i$. Let $R$ negate the index modulo $h$.
Form the Goethals--Seidel array \cite{gs}
\[
 \begin{pmatrix}
 A & BR & C_0R & D_0R\\
 -BR & A & -D_0\tr R & C_0\tr R\\
 -C_0R & D_0\tr R & A & -B\tr R\\
 -D_0R & -C_0\tr R & B\tr R & A
 \end{pmatrix}
             =\mathsf X M+\mathsf Y N+\mathsf Z L.
\]
For any real substitution the array's Gram matrix is block diagonal
with four copies of $AA\tr+BB\tr+C_0 C_0\tr+D_0D_0\tr$. This follows
by commuting circulants and using $RB=B\tr R$, and likewise for the
others. The three coefficient matrices have disjoint supports covering
all cells. By \eqref{acf}, $M+2N$ and $3M-N+7L$ have scalar Gram
matrices with scalars $14h-4$ and $28h-8$.

Two occurrences of $\pm\mathsf X$ must be in distinct words. Indeed
at an offset between two occurrences in one word, the product
of those entries would be odd. If the offset is not self-inverse this
contradicts $R_\alpha(t)=0$ modulo two. At a nonzero self-inverse
offset, all products occur twice and a single odd pair contradicts
the same equality modulo four. Thus $M$ has weight two and orthogonal
rows. Its support splits into $2h$ all-ones blocks of order two after
row and column permutations, since any rows meeting must meet twice.

Take $P=M\otimes D+N\otimes(2D-\J_7)+L\otimes\J_7$.
On the constant direction in the second factor this acts as $3M-N+7L$.
On its orthogonal complement it acts as $(M+2N)\otimes D$, with
$DD\tr=2I$ there. Thus $PP\tr=(28h-8)I$. Its only zeros are the
holes of $D$ at positions of $M$. Permuting to group the pairs above
and reading each group by point then tag gives $2h$ copies of $Z$ as
zero indicator. Reserve the last copy for $E$. Lemmas~\ref{matching}
and~\ref{paley} finish the proof.
\end{proof}

\newpage
\sect{The certificate for order 7924}

Take $h=71$. Then $p=1973$ is prime, $a=1974$, $w=1988$, $m=1981$.
The intermediate weighing matrices $W_1,W_2$ have orders $3976,3948$
and common weight $1981$. The following words are specified on zero
and the ten cosets $7^i\langle 7^{10}\rangle$ in $(\Z/71)^\times$.
The element $7$ has order $70$. An uppercase letter has positive sign
and its lowercase counterpart negative sign.
\begin{center}
\begin{tabular}{c|c|*{10}{c}}
\toprule
& $0$ & \multicolumn{10}{c}{coset exponent $i$}\\
& &0&1&2&3&4&5&6&7&8&9\\ \midrule
$s_0$&\texttt{X}&Y&Y&y&y&Y&y&Y&Y&y&y\\
$s_1$&\texttt{Y}&Z&Y&Y&Y&y&Y&y&y&z&y\\
$s_2$&\texttt{X}&Y&Y&y&y&y&Y&y&y&y&Y\\
$s_3$&\texttt{Y}&Y&z&Y&Z&y&y&Y&Y&y&Z\\
\bottomrule
\end{tabular}
\end{center}
Only five nonzero shifts need checking. Correlation is invariant
under the subgroup and under negation, which adds five to the coset
exponent. Here are the individual contributions to \eqref{acf},
with the first column for shift zero and the others for $7^i$.
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{c|rrrrrr|rrrrrr}
\toprule
&\multicolumn{6}{c|}{$\alpha$}&\multicolumn{6}{c}{$\beta$}\\
$t$&0&1&7&49&59&58&0&1&7&49&59&58\\ \midrule
$s_0$&281&$-4$&$-40$&28&0&$-4$&79&$-1$&$-17$&7&7&$-1$\\
$s_1$&228&8&28&$-12$&0&$-40$&743&$-5$&$-21$&$-45$&$-49$&67\\
$s_2$&281&8&$-4$&32&$-32$&28&79&$-5$&$-1$&15&$-1$&7\\
$s_3$&200&$-12$&16&$-48$&32&16&1079&11&39&23&43&$-73$\\ \midrule
sum&990&0&0&0&0&0&1980&0&0&0&0&0\\\bottomrule
\end{tabular}
\end{center}
\noindent
The entries in the last row prove \eqref{acf}. Thus $H(7924)$ follows from Theorem~\ref{criterion}.

\paragraph{Reproduction.}
The program \texttt{hadamard7924.py} uses the basis $(1,\sqrt2)$
over $\F_{1973}$ and $g=2+\sqrt2$. It checks directly that
$g^{1974}=2$ and that its first $1974$ powers, starting at $1$,
represent distinct lines. These facts suffice in Lemma~\ref{paley}.
For the paired positions of $M$ take $(b,j),(b+2,-j)$ in that order
for $b=0,1$ and $0\le j<71$, on both axes. Keep the original row and
column slots when applying the two-by-two matrices, putting sums
in the earlier slots in the stated pairings (the $W_1$ slot first
for pairs between matrices).

As a separate check of the expanded matrix, all $62\,789\,776$
entries are signs and each of the $31\,390\,926$ unordered pairs of
distinct rows has Hamming distance $3962$. The SHA-256 digest of
the row-major signed bytes ($+1$ as \texttt{01}, $-1$ as \texttt{ff}) is
\begin{center}\small\ttfamily
554a101157ed2786971c38f15414431237813793ebc473178ee854cd55d237fa
\end{center}

\newpage
\sect{Finding the words and the scope of the method}

The values in the two substitutions come from the row sum and
the action on the orthogonal complement of the constants of the
three order-seven blocks $D,2D-\J_7,\J_7$. This reduces a search
for a matrix of order $1988$ with prescribed zeros to two simultaneous
periodic correlation conditions on four words.

Here is one small search that recovers the example up to choices of
representatives. Fix the letters at zero to $\mathsf X,\mathsf Y,
\mathsf X,\mathsf Y$ and allow only $\pm\mathsf Y,\pm\mathsf Z$ on
the ten nonzero cosets. If $y,z$ are the signed counts of
$\mathsf Y,\mathsf Z$ on these cosets, the two word sums are
\[
 (\alpha(s(0))+14y,\ \beta(s(0))-7y+49z).
\]
For each substitution the squares of the four sums must add to
the required weight, by summing \eqref{acf} over all shifts.
One choice passing these two tests is as follows.
\begin{center}
\begin{tabular}{crrr|rr}
\toprule
& number of $\pm\mathsf Z$ & $y$ & $z$ & $\alpha$ sum & $\beta$ sum\\\midrule
$s_0$ &0&0&0&1&3\\
$s_1$ &2&0&0&2&$-1$\\
$s_2$ &0&$-2$&0&$-27$&17\\
$s_3$ &3&1&1&16&41\\\bottomrule
\end{tabular}
\end{center}
For each row list the distinct permutations of the ten coset letters
with the specified counts. Record the two vectors of correlations
at the first four nonzero shifts. For words with fixed counts,
the fifth correlation is determined by the word sum and the
zero-shift value. Store the vector sums for pairs $(s_0,s_1)$ in
a dictionary and look up the negatives of sums for $(s_2,s_3)$.
The two zero-shift totals follow from the counts. The companion script \texttt{find\_words.py} finds 25 matches among
distinct correlation profiles with these counts, including the one in
Section~4. No exhaustiveness claim is needed.

The method borrows the complementary pairing in Young's density
argument but dispenses with adding extra copies to correct the
omissions. In the smaller case $u=1$, Lemma~\ref{matching}
includes the conference-based construction at $4(p+2)$ discussed
in \cite[\S4]{survey}, related to the weighing-matrix formulation
of Kline \cite{kline}. Here the weight-eight completion comes from
the action of the cyclic group of order seven. The fixed shift
$p=m-8$ limits Theorem~\ref{criterion} to a density-zero family
even if suitable words exist for every eligible $h$. Progress on
density would require varying the gap or replacing the prime-power
condition by a substantially more flexible input.


\begin{thebibliography}{9}\small
\bibitem{survey} R. Egan, I. S. Kotsireas, S. London and P. \'O Cath\'ain,
\href{https://arxiv.org/abs/2610.27175v3}{Recent progress in the construction of Hadamard matrices},
arXiv:2610.27175v3, 13 December 2026, Table~5.
\bibitem{explorer} Hadamard Matrix Explorer, version 78,
\href{https://www.math74.com/Hadamard/unknown.html}{Unknown orders up to 10000},
December 2026, consulted 28 December 2026.
\bibitem{gs} J.-M. Goethals and J. J. Seidel, A skew Hadamard matrix of order 36,
\emph{J. Austral. Math. Soc.} \textbf{11} (1970), 343--344.
\bibitem{kline} J. Kline, \href{https://doi.org/10.5281/zenodo.24519197}{Hadamard matrices of orders 5164 and 8332 from real weighing matrices}, Zenodo, 2026.
\bibitem{paley} R. E. A. C. Paley, On orthogonal matrices,
\emph{J. Math. Phys.} \textbf{12} (1933), 311--320.
\bibitem{young} C. Young, \href{https://hexagonmath.org/2612.10047v1}{Almost all multiples of eight are Hadamard orders}, Hexagon 2612.10047v1, 28 December 2026.
\end{thebibliography}
\end{document}